\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Sharp restoration of passive boundary observability by a single static asymmetry: Minimal energy calibration and two-channel conditioning},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\spanR}{\operatorname{span}_{\mathbb R}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\N}{\mathcal N}
\newcommand{\E}{\mathcal E}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\id}{\mathbf 1}
\allowdisplaybreaks[2]
\title{\textbf{Sharp restoration of passive boundary observability\\by a single static asymmetry}\\[3pt]\large Minimal energy calibration and two-channel conditioning in a four-spin chain}
\author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 \quad (Revision 2)}
\begin{document}
\maketitle
\begin{abstract}
We study passive reconstruction of arbitrary initial states of a four-spin chain from joint expectations on its two end spins. Equal left and right boundary \(ZZ\) couplings enforce a restricted symmetry on one conserved parity sector, even in the presence of a prescribed \(X_1X_2\) perturbation. With equality of energy-projector populations stipulated as an exact prior, a fixed 32-real-dimensional space of differences is invisible throughout the symmetric family, and is exactly the kernel generically, including at a rational witness with simple energies and distinct nonzero ordered gaps. Changing only the two boundary \(ZZ\) coefficients to \(2+\delta\) and \(2-\delta\), an exact rank-480 first-jet block certificate proves sharp worst-direction separation of order \(|\delta|\) for sufficiently small nonzero \(\delta\) of either sign, on any fixed bounded nonempty open time window and on an explicit fixed menu of 241 interior times. A strictly positive transported isospectral pair with equal actual populations realizes the upper order. We then remove the exact population prior. On the same fixed menu the boundary-only real rank is exactly 244, including trace, with a 12-dimensional energy-diagonal kernel. Twelve additional predetermined scalar linear expectations are necessary for arbitrary-state recovery, even without requiring their observables to commute with the Hamiltonian, and the first twelve powers of the actual normalized Hamiltonian suffice. For separately bounded deterministic boundary and moment errors \(\epsilon,\zeta\), the minimax half-trace risk is \(\Theta(\min\{1,\epsilon/|\delta|+\zeta\})\), uniformly on a small punctured neighborhood of balance and all error paths. Uniform separation of the constant and nonconstant frequency coefficients and an exact diagonal trace-pairing certificate prevent amplification of moment errors by \(1/|\delta|\). Exact arithmetic checkers and physical indistinguishable or near-indistinguishable pairs accompany the proof. The conclusions are specific to the known static witness and fixed menu, not a generic Hamiltonian or experimental-performance result.
\end{abstract}

\section{Problem and results}
A passive dynamical record replaces some direct measurements by known evolution followed by measurements of the available observables. Its linear observability criterion can be expressed using finite Krylov spaces \cite{Peruzzo,Kech}; symmetry can prevent informational completeness even when an orbit contains many distinct frequencies \cite{Merkel}. For boundary access to an interacting chain, the restricted operator algebra matters as much as the spectrum. This paper addresses a particular negative-to-positive question: can a single physical, static imbalance in two couplings restore all directions hidden by the balanced chain, and how stable is the resulting record as the imbalance tends to zero? A second question is whether the exact energy-population prior can be replaced by a minimal set of scalar calibrations, with a sharp quantitative account of boundary and calibration errors on the same fixed time menu. We answer this question for the actual static witness, without assuming equality of populations for arbitrary initial states.

We use the following balanced four-spin Hamiltonian, with usual Pauli conventions, tensor order \(1,2,3,4\), and \(\hbar=1\):
\begin{equation}
\begin{split}
H^{\rm bal}={}&J_\partial(Z_1Z_2+Z_3Z_4)
+J_b(X_2X_3+Y_2Y_3+\Delta_z Z_2Z_3)\\
&+h_\partial(Z_1+Z_4)+\varepsilon X_1X_2.
\end{split}
\label{eq:family}
\end{equation}
All coefficients are real and fixed for each experiment. The accessible spins are \(1,4\); the full boundary algebra acts trivially on \(2,3\). The \(X_1X_2\) term can break the older bulk parity \(Z_2Z_3\), but does not remove the restricted symmetry below. Separating a particular pair by a perturbative signal is not sufficient to establish arbitrary-state identifiability.

For the restoration question fix, exactly,
\begin{equation}
(J_\partial,J_b,\Delta_z,h_\partial,\varepsilon)
=(2,3,2,5,1/10).
\label{eq:witness}
\end{equation}
The only change is the imbalance of the end \(ZZ\) coefficients, defining
\begin{equation}
\begin{split}
H_\delta={}&(2+\delta)Z_1Z_2+(2-\delta)Z_3Z_4\\
&+3(X_2X_3+Y_2Y_3)+6 Z_2Z_3
+5(Z_1+Z_4)+\tfrac1{10}X_1X_2\\
={}& H_0+\delta W,\qquad W=Z_1Z_2-Z_3Z_4.
\end{split}
\label{eq:Hdelta}
\end{equation}
Here \(H_0\) already includes \(\varepsilon=1/10\). The setting \(\delta\) is known and not switched during a record. There are no extra pulses, bulk readouts, or products of operators at different times. Expectations at different times refer to identically prepared systems, separately evolved and measured. For Theorems~\ref{thm:blind} and~\ref{thm:restore} no state-preparation restriction apart from the prior below is imposed. That prior is removed in Theorem~\ref{thm:calibrated-conditioning}, where scalar expectations are supplied instead.

Let \(I=(a,b)\) be any fixed bounded open real time interval with \(a<b\). Write \(A_\alpha=\sigma_1^u\sigma_4^v\) for the 16 boundary Pauli seeds (\(u,v\in\{I,X,Y,Z\}\)); all have operator norm one. On \(\Herm(16)\), a real Hilbert space of dimension 256 with inner product \(\Tr(DB)\), define
\begin{align}
 (F_\delta D)_\alpha(t)&=\Tr\!\left(D e^{itH_\delta}A_\alpha e^{-itH_\delta}\right), \label{eq:record}\\
 \E_\delta&=\{D=D^\dagger:\Tr(DP_E(H_\delta))=0
  \ \text{for every distinct energy }E\}. \label{eq:prior}
\end{align}
Here \(P_E(H_\delta)\) is the full spectral projector for the distinct energy \(E\). Thus the two states have exactly the same populations under the \emph{actual} Hamiltonian, not necessarily the same populations as a function of \(\delta\). This is stipulated side information, not a new observable extracted from the boundary. The sum of the projectors implies \(\Tr D=0\); every such direction can be scaled to a difference of strictly positive states centered at \(\id/16\).

For the sup norm on the window write
\begin{equation}
s_I(\delta)=\inf_{\substack{D\in\E_\delta\\\|D\|_{\HS}=1}}
\max_\alpha\sup_{t\in I}|(F_\delta D)_\alpha(t)|.
\label{eq:s}
\end{equation}
This norm is equivalent, with fixed factors at most 16, to the supremum over all Hermitian boundary observables of operator norm at most one: the Pauli expansion coefficients on the four-dimensional boundary have absolute value at most one. We will also use the vector \(L^2(I;\mathbb R^{16})\) norm and the maximum over a finite menu of times. Forward evolution requires an interval of positive times, which is covered by the result; the mathematical formulation permits any fixed real interval.

\begin{theorem}[Balanced blindness]\label{thm:blind}
For every real parameter tuple in \eqref{eq:family}, boundary expectations on a nonempty open time interval, together with the energy-population prior for that Hamiltonian, leave a common 32-real-dimensional subspace \(\N\) invisible. At \eqref{eq:witness} and on a nonempty real Zariski-open generic subset of the balanced parameter family, the invisible space is exactly \(\N\); the augmented real rank on \(\Herm(16)\) is 224 at the witness. There exist strictly positive isospectral states with identical boundary time traces and equal energy populations, at half-trace distance \(1/4\). The witness has 16 simple energies and 240 pairwise distinct nonzero ordered gaps.
\end{theorem}

\begin{theorem}[Sharp static-asymmetry restoration]\label{thm:restore}
Fix \eqref{eq:witness} and \eqref{eq:Hdelta}. For every fixed \(I=(a,b)\) as above there are constants \(c_I,C_I,\delta_I>0\), independent of \(D,\delta\), such that
\[
c_I|\delta|\le s_I(\delta)\le C_I|\delta|,
\qquad 0<|\delta|<\delta_I,\qquad s_I(0)=0.
\]
The same order holds with the vector \(L^2\) norm, and with the finite-menu norm defined using all boundary Pauli expectations at the 241 fixed times
\begin{equation}
t_j=a+\frac{b-a}{4}+jh,\quad j=0,\ldots,240,
\qquad h=\min\left\{\frac{b-a}{482},\frac1{100}\right\}.
\label{eq:menu}
\end{equation}
The rank-480 first-jet certificate includes all Hermitian correction directions and the derivative of the exact energy prior. Both signs of \(\delta\) are covered. The matching upper order is witnessed by strictly positive isospectral states with equal populations under \(H_\delta\) and half-trace distance exactly \(1/4\).
\end{theorem}

In particular arbitrary equal-population states are identifiable for sufficiently small nonzero imbalance, not merely a chosen pair or a fixed subspace of candidate differences. The result is local to the rational witness; neither an all-Hamiltonian restoration statement nor a leading optimal rate constant is asserted.

The equal-population result does not imply injectivity of the boundary data on all states. Section~\ref{sec:calibrated-conditioning} establishes the complementary arbitrary-state theorem. For the same actual Hamiltonian and fixed 241-time menu, the boundary rank at small nonzero imbalance is 244, including trace. The remaining 12-dimensional blind space is entirely energy-diagonal. Twelve additional predetermined scalar linear expectations are necessary, and the first twelve normalized actual energy powers suffice. Theorem~\ref{thm:calibrated-conditioning} proves the uniform two-channel deterministic half-trace minimax law
\[
R_\delta(\epsilon,\zeta)\asymp
\min\{1,\epsilon/|\delta|+\zeta\}
\]
for nonzero \(\delta\) in a fixed sufficiently small two-sided neighborhood of zero. Here \(\epsilon\) denotes the boundary error and \(\zeta\) the moment error; neither is the fixed coefficient \(\varepsilon=1/10\) in the Hamiltonian. At exactly zero imbalance the original strictly positive invisible pair gives a nonzero risk floor even with exact data. These results count scalar linear expectations, not apparatus settings or copies.

\section{Balanced obstruction and the finite row algebra}
\subsection{Row criterion}
For a fixed Hamiltonian \(H\), let \(\mathcal M_H(B)=i[H,B]\), a real linear map on Hermitian matrices. The scalar functions in \eqref{eq:record} are entire in the complex time variable. Vanishing on any nonempty real open interval is equivalent to vanishing of all Taylor coefficients at zero, even when zero is outside the interval. Thus the relevant augmented row space is
\begin{equation}
\mathcal R_H=\spanR\{\mathcal M_H^k A_\alpha: k\ge0,\alpha\}
+\spanR\{\id,H,\ldots,H^{15}\}.
\label{eq:rowspace}
\end{equation}
The powers in \eqref{eq:rowspace} span exactly the energy-projector row space: for every distinct \(E\),
\[
P_E=\prod_{F\ne E}\frac{H-F\id}{E-F},
\qquad H^k=\sum_E E^kP_E.
\]
This holds even at degeneracy and imposes only the population of the whole degenerate energy subspace. The invisible differences are precisely \(\mathcal R_H^\perp\). Because \(\id\) is a row, any nonzero kernel direction gives two trace-one strictly positive indistinguishable states after scaling around \(\id/16\). Full rank 256 is therefore the criterion for all-state injection subject to the prior.

\subsection{Restricted symmetry}
Set
\[
 P=Z_1Z_2Z_3,\quad T=Z_4,\quad Q=PT,\quad
 S=X_2X_3,\quad \Pi_-=(\id-Q)/2.
\]
The first three commute with both \eqref{eq:family} and \eqref{eq:Hdelta}. Every off-diagonal term flips two of spins 1--3, and never spin 4. The four joint \((p,s)\) sectors of \(P,T\) each have dimension four. \(S\) preserves these sectors.
The identity \(QZ_1Z_2=Z_3Z_4\) yields
\[
\Pi_-(Z_1Z_2+Z_3Z_4)=0,\qquad W=2\Pi_- Z_1Z_2.
\]
All other terms of \eqref{eq:family} commute with \(S\). Hence at balance, \([H^{\rm bal},\Pi_- S]=0\) and the restriction \(H_-\) to \(\ran\Pi_-\) commutes with \(S_-\), the restriction of \(S\). This is not a claim that \(S\) commutes with \(H^{\rm bal}\) globally.

Every boundary \(A\) commutes with \(S\) but need not commute with \(Q\). On the minus sector the compression identity is
\begin{equation}
(\Pi_- e^{itH^{\rm bal}}A e^{-itH^{\rm bal}}\Pi_-)|_-
=e^{itH_-}(\Pi_- A\Pi_-)|_-e^{-itH_-}.
\label{eq:compress}
\end{equation}
It follows simply from conservation of \(Q\); no preservation of \(Q\) by \(A\) is required. The right side commutes with \(S_-\), as do all compressed functions of \(H^{\rm bal}\).

Within each fixed \((p,s)\) sector, \(S\) is a fixed-point-free permutation of the computational basis, with two eigenvalues \(+1\) and two \(-1\). In the eight-dimensional \(Q=-1\) sector the two \(S\) eigenspaces therefore each have dimension four. Define
\begin{equation}
\N=\{D=D^\dagger:\Pi_-D\Pi_-=D,\ SDS=-D\}.
\label{eq:N}
\end{equation}
In the \(S\) decomposition this consists of off-diagonal blocks \(C,C^\dagger\) with \(C\in\mathbb C^{4\times4}\), zero outside the minus sector. Its real dimension is \(2(4)(4)=32\). Every record row compressed to the minus sector is \(S\)-even; pairing with \(D\in\N\) gives zero by conjugation with \(S\). Thus \(\N\subseteq\mathcal R_{H^{\rm bal}}^\perp\) and
\begin{equation}
\rank\mathcal R_{H^{\rm bal}}\le224.
\label{eq:upperbase}
\end{equation}
This universal obstruction does not rely on simple energies, nondegenerate gaps or nonvanishing parameters.

For a concrete alias put
\begin{equation}
K=\Pi_- Z_1Z_2=\tfrac12(Z_1Z_2-Z_3Z_4),\qquad
\rho_\pm=\frac{\id\pm K/2}{16}.
\label{eq:pair0}
\end{equation}
Then \(K\in\N\), \(K^2=\Pi_-\), \(\Tr K=0\), and its eigenvalues are \(+1\) four times, \(-1\) four times and \(0\) eight times. Thus both states have eigenvalues \(3/32,1/32\) each with multiplicity four and \(1/16\) with multiplicity eight. They are strictly positive and isospectral. Their difference is \(K/16\), with global half-trace distance \(\frac12\|K/16\|_1=1/4\). Their boundary reduced states are exactly \(\id_4/4\) at every time, and their energy populations are \(\rank(P_E)/16\) even at degeneracy.

\subsection{Four conjugation grades}
Conjugation by \(P,T\) yields four mutually orthogonal real grades \(g=(g_P,g_T)\), with 0 denoting even and 1 odd. Each grade has dimension 64: on Pauli words, \(g_P\) is the parity of the number of \(X,Y\) on sites \(1,2,3\), and \(g_T\) is the presence of \(X,Y\) on site 4. Because \(H\) and \(W\) commute with \(P,T\), the corresponding commutator generators preserve the grades. There are four boundary seeds in each grade, and all energy powers have grade 00. Cayley--Hamilton on each 64-dimensional invariant grade shows that \(k=0,\ldots,63\) exhausts the Krylov span of each seed, without gap assumptions.

The invisible space \(\N\) splits into 16 directions of grade 00 and 16 of grade 11. In each of the two minus joint sectors, the opposite-\(S\) \(2\times2\) complex block and its adjoint contribute eight real directions (grade 00). Between the two minus joint sectors, opposite-\(S\) blocks contribute another sixteen real directions (grade 11, as both \(P,T\) signs change). The other grades have no such directions. Thus the base augmented rank upper bounds are \(48,64,64,48\) grade by grade.

\section{The rational witness: spectrum and exact base rank}
\label{sec:witness}
\subsection{Sector reduction and gap certificate}
In a fixed joint sector of \(P,T\), introduce computational signs \(u=z_1z_2,\ v=z_2z_3\). Their inverse is \(z_1=pv,\ z_2=pvu,\ z_3=pu,\ z_4=s\). In the ordering \((u,v)=(++,+-,-+,--)\), denote Pauli matrices on these two coordinates by \(X_u,Z_u,X_v,Z_v\). The balanced general block is
\[
 H^{\rm bal}_{p,s}=J_\partial(1+ps)Z_u+
 (J_b\Delta_z+h_\partial p)Z_v+h_\partial s\id
 +\varepsilon X_v+J_b X_u(\id-Z_v).
\]
Indeed the exchange flips \(u\) only at \(v=-1\) with amplitude \(2J_b\), whereas \(X_1X_2\) flips \(v\) only. \(S\) acts as \(X_u\). For \eqref{eq:Hdelta} this becomes
\begin{equation}
H_{\delta;p,s}=[2(1+ps)+\delta(1-ps)]Z_u
 +(6+5p)Z_v+5s\id+\tfrac1{10}X_v+3X_u(\id-Z_v).
\label{eq:blocks}
\end{equation}
Only the two minus sectors acquire \(2\delta Z_u\). At balance they split further by \(X_u=r=\pm1\), with general balanced eigenvalues
\[
h_\partial s+J_br\ \pm\
\sqrt{(J_b\Delta_z+h_\partial p-J_br)^2+\varepsilon^2}.
\]

Set \(L=10H_0\). The four characteristic polynomials \(f_{p,s}(x)=\det(x\id-L_{p,s})\) are
\begin{align*}
f_{++}&=x^4-200x^3-16002x^2+3392200x-38383999,\\
f_{+-}&=(x^2+40x-6001)(x^2+160x-13201),\\
f_{-+}&=(x^2-160x+5999)(x^2-40x-1201),\\
f_{--}&=x^4+200x^3+7998x^2-128200x-7999 .
\end{align*}
These follow from the four-by-four blocks; the supplied checkers also build \(L\) directly in computational or Pauli coordinates. With \(f=\prod f_{p,s}\), exact polynomial arithmetic gives \(\gcd(f,f')=1\) over \(\mathbb Q\). To test gaps without numerical spectral tolerances, form
\begin{equation}
G(x)=\prod_{(p,s),(p',s')}
\det\bigl(x\id_{16}-(L_{p,s}\otimes\id_4-
                     \id_4\otimes L_{p',s'})\bigr).
\label{eq:gap}
\end{equation}
Its roots are the 256 ordered gaps, with multiplicities. Equivalently \(G(x)=\operatorname{Res}_u(f(u),f(u-x))\). The quotient \(q_G=G/x^{16}\) is an integer monic polynomial of degree 240, satisfies \(q_G(0)\ne0\), and has \(\gcd(q_G,q_G')=1\) over \(\mathbb Q\). This is verified both by the exact Kronecker construction and by the modular resultant certificate (prime 1000003): \(f\) has derivative gcd degree zero, and \(q_G\) reduces to degree 240 with constant residue \(-134332\) and derivative gcd degree zero. Monicity preserves degree on reduction, so a nonzero discriminant mod the prime proves square-freeness in characteristic zero. Thus there are 16 simple energies and 240 distinct nonzero ordered gaps; the 16 zero gaps are retained in the single constant-frequency mode. Rescaling by 10 preserves these multiplicities. Simplicity of energies and of nonzero gaps persists for sufficiently small \(|\delta|\).

\subsection{Base rank and genericity}
At this witness write all rows \(\mathcal M_L^k A_\alpha\) for \(0\le k\le63\), and \(L^j\) for \(0\le j\le15\). Rescaling from \(H_0\) multiplies each corresponding row by the nonzero fixed factor \(10^k\) or \(10^j\).
The exact modular base rank results are
\begin{table}[htbp]
\centering
\caption{Real base rank at the rational witness. Boundary-only ranks and combined ranks are certified by matching integer-minor lower bounds and analytic upper bounds. Energy powers alone have rank 16.}
\label{tab:base}
\begin{tabular}{lrrrrr}
\toprule
Rows & 00 & 01 & 10 & 11 & Total\\
\midrule
Boundary only &36&64&64&48&212\\
Boundary + energy powers &48&64&64&48&224\\
\bottomrule
\end{tabular}
\end{table}

For boundary-only grade 00 the simple witness spectrum gives an improved upper bound: the two plus sectors each allow at most 12 real off-diagonal directions, and the two minus sectors each at most four (only the two same-\(S\) two-dimensional blocks). This totals 32 off-diagonal directions. Projecting the four seeds onto the zero-frequency energy-diagonal subspace generates at most four more directions, since the generator kills that subspace. Hence rank is at most 36 in grade 00. Together with the grade upper bounds of Sec.\ 2, Table~\ref{tab:base} is exactly saturated. For the augmented rows the matching lower certificate gives kernel exactly \(\N\). The original and independent checkers certify the minors; the arithmetic and reproduction procedure are described in Sec.\ \ref{sec:repro}.

The entries of this finite augmented row matrix in the balanced family are real polynomials in the original five parameters (including the product \(J_b\Delta_z\)). A nonzero 224-minor at \eqref{eq:witness} is therefore a nonzero polynomial. Its nonvanishing set is nonempty and real Zariski-open; there the universal upper bound \eqref{eq:upperbase} is saturated. Equivalently the set of maximal rank is the complement of the common zero locus of all 224-minors. Exceptional parameter choices can only increase nullity. This completes Theorem~\ref{thm:blind}; it claims neither a classification of those exceptions nor a conditioning bound in the balanced family.

\section{First-jet transversality under the static imbalance}
\label{sec:jet}
A nonzero first-order trace of each old hidden vector is not by itself sufficient for a uniform lower bound on all normalized differences. A moving direction may add an order-\(\delta\) correction from the visible subspace and cancel its first-order signal. Furthermore, the constraint on energy populations itself changes under the same \(H_\delta\). We must test the full first-order block.

Use \(L_\delta=10H_\delta=L+\delta V\), \(V=10W\), and \(M_\delta(B)=i[L_\delta,B]\). Define \(A(\delta)\) as the \(1040\times256\) real trace-functional matrix of the 16 seeds and 64 powers each, together with all 16 energy powers (including identity). Write \(A_0=A(0),\,A_1=A'(0)\). For a boundary seed, let \(B_k(\delta)=M_\delta^k(A_\alpha)\), and write \(B_k,B'_k\) for its base and first derivative. Similarly \(C_k(\delta)=L_\delta^k\). Their exact recurrences are
\begin{align}
 B_{k+1}&=i[L,B_k],&
 B'_{k+1}&=i[L,B'_k]+i[V,B_k],& B'_0&=0, \label{eq:jetboundary}\\
 C_{k+1}&=LC_k,& C'_{k+1}&=LC'_k+VC_k,& C_0&=\id,\ C'_0=0.
 \label{eq:jetenergy}
\end{align}
The energy derivative is Hermitian as a sum because it differentiates a polynomial of Hermitian matrix powers. Equivalently Jordan multiplication \(J_L(B)=(LB+BL)/2\) gives \(C_{k+1}=J_L C_k\), \(C'_{k+1}=J_L C'_k+J_V C_k\), by differentiating the identity at every \(\delta\). This alternative is used in the independent check. The scaling \(10^k\) applies to both jet components, so ranks and the quotient test are unchanged. By the grade algebra both matrices have the same four grade blocks; local row numbers are 272 for 00 and 256 for each other grade.

\begin{lemma}[Full quotient rank criterion]\label{lem:jet}
Let \(r=\rank A_0\), \(K_0=\ker A_0\), and let
\(q=\rank(K_0\ni x\mapsto[A_1x]\in\mathbb R^{1040}/\ran A_0)\).
Then the block matrix
\[
\mathcal B=\begin{pmatrix}A_0&0\\ A_1&A_0\end{pmatrix}
\]
has rank \(2r+q\le256+r\). If equality holds, the equations \(A_0x=0,\ A_1x+A_0y=0\) force \(x=0\) for arbitrary Hermitian \(x,y\).
\end{lemma}
\begin{proof}
The kernel consists of these two equations. Project it onto its first coordinate. The image is the kernel of the quotient map on \(K_0\), of dimension \(256-r-q\). For each first coordinate in the image the solutions in the second coordinate form an affine copy of \(K_0\), of dimension \(256-r\). Thus the block nullity is \(2(256-r)-q\), proving the formula. Equality means \(q=\dim K_0\), so the projected kernel is zero. No restriction on the correction \(y\) has been imposed.
\end{proof}

\begin{table}[htbp]
\centering
\caption{First-jet block certificate. The final column is the rank in the quotient of the old row-map image. All entries coincide for the original checks at 1009, 10007, 1000003 and the independently implemented check at 65537.}
\label{tab:jet}
\begin{tabular}{lrrrr}
\toprule
Grade & Rows of \(A_0\) & \(\rank A_0\) & \(\rank\mathcal B\) & \(q_g\)\\
\midrule
00 &272&48&112&16\\
01 &256&64&128&0\\
10 &256&64&128&0\\
11 &256&48&112&16\\
\midrule
Total &1040&224&480&32\\
\bottomrule
\end{tabular}
\end{table}

The finite-field checks of \eqref{eq:jetboundary}--\eqref{eq:jetenergy} give Table~\ref{tab:jet}. A rank modulo a prime of an integer matrix is a lower bound over \(\mathbb Q\) and \(\mathbb R\), since a minor nonzero modulo that prime is nonzero as an integer determinant. Modular rank is not an upper bound. The analytic \(\N\) inclusion and witnessed base rank give \(r=224\), \(K_0=\N\), and Lemma~\ref{lem:jet} gives the real upper bound \(256+224=480\). The computed lower bound attains it. Hence \(q=32\): the old hidden space is fully transverse to the old image at first order. In particular,
\begin{equation}
A_0x=0,\qquad A_1x+A_0y=0
\quad\Longrightarrow\quad x=0,\ y\in\N .
\label{eq:transversality}
\end{equation}
This is a full real \(512\)-coordinate test, not a derivative rank restricted to hidden directions. The energy rows in both equations are those of the actual moving constraint.

\section{From the jet certificate to actual time observations}
\label{sec:time}
\subsection{Continuous windows}
Introduce the proof map
\[
\mathsf B_\delta=(F_\delta,\mathsf C_\delta),\qquad
\mathsf C_\delta D=(\Tr(DL_\delta^k))_{k=0}^{15}.
\]
The second component represents the prior in \eqref{eq:prior}, not extra observed data. The target norm is the sum of the observation norm and the Euclidean norm of the energy vector. For bounded \(I\), \(\mathsf B_\delta\) is real analytic in operator norm from the fixed Hermitian domain into either the sup norm of the record or the vector \(L^2\) norm, with a uniform first-order Taylor remainder \(O_I(\delta^2)\). Matrix exponential power series and their derivatives converge uniformly on compact sets in \((t,\delta)\); the domain is finite dimensional. The same expansion holds for any finite time menu.

If \(\mathsf B_0 x=0\) and \(\mathsf B'_0x+\mathsf B_0y=0\), all the respective scalar time functions vanish on \(I\). In the \(L^2\) case, continuity upgrades almost-everywhere zero to pointwise zero on the interval. Entire time analyticity then gives zero Taylor coefficients at zero. Differentiation in time and \(\delta\) commutes by joint analyticity and yields \eqref{eq:jetboundary}, with the fixed \(10^k\) rescaling; the energy vectors yield \eqref{eq:jetenergy}. By \eqref{eq:transversality}, \(x=0\). Likewise the base map has kernel exactly \(\N\). This is a proof about actual time traces on \(I\), not a demand to observe high time derivatives. Nor does it use point evaluation as a continuous operator on arbitrary \(L^2\) functions.

\subsection{Fixed 241-time menu: no first-order frequency shifts}
\label{subsec:menu}
The finite menu requires an additional argument. Locally label the 16 simple eigenvalues \(E_j(\delta)\) and spectral projections \(P_j(\delta)\) analytically (by isolated resolvent contours or simple roots of the characteristic polynomial and interpolation). On \(Q=+1\), \(W=0\); on \(Q=-1\), \(S\) commutes with \(H_0\) and anticommutes with \(W\). The unitary involution \(\mathcal U=(\id-\Pi_-)+\Pi_-S\) conjugates \(H_\delta\) to \(H_{-\delta}\). Since the spectral labels are simple at zero, every \(E_j(\delta)\) is even near zero. Equivalently \(E'_j(0)=\langle j,0|W|j,0\rangle=0\), as minus-sector eigenvectors have definite \(S\). No actual pulse corresponding to \(\mathcal U\) is used.

The spectral representation for arbitrary Hermitian \(D\) is
\begin{equation}
(F_\delta D)_\alpha(t)=\sum_{j,k=1}^{16}
 e^{it(E_j(\delta)-E_k(\delta))}
 \Tr(D P_j(\delta)A_\alpha P_k(\delta)).
\label{eq:specF}
\end{equation}
At zero, the frequency set is \(\Omega=\{0\}\cup\{E_j(0)-E_k(0):j\ne k\}\), exactly 241 distinct frequencies by Sec.\ \ref{sec:witness}. Differentiating \eqref{eq:specF} in \(\delta\) could normally yield terms \(it(E'_j-E'_k)e^{it\omega}\). Here \emph{every} \(E'_j(0)=0\), so these terms vanish for all \(D\), not merely for the old kernel. Both \(F_0x\) and \(F'_0x+F_0y\), componentwise, belong to the same complex span of the exponentials \(e^{it\omega}\), \(\omega\in\Omega\). The zero-gap coefficients sum to one constant term. Thus no confluent Vandermonde or extra derivative frequencies are necessary. The argument does not assume that the nonzero-\(\delta\) frequencies remain fixed.

Choose the times \eqref{eq:menu}. Since \(h>0\) and \(240/482<1/2\), they are distinct and strictly interior. The bound
\[
\|H_0\|_{\op}\le4+6+6+10+0.1=26.1
\]
uses \(\|X_2X_3+Y_2Y_3\|_{\op}=2\). Hence for different \(\omega,\omega'\in\Omega\),
\[
0<|\omega-\omega'|h\le104.4/100=1.044<2\pi,
\]
so the nodes \(z_\omega=e^{i\omega h}\) are pairwise distinct. The square matrix of evaluations is
\[
 (e^{i\omega t_j})_{j,\omega}
 =(z_\omega^j)_{j,\omega}\operatorname{diag}(e^{i\omega t_0}).
\]
The Vandermonde factor has nonzero determinant and the diagonal factor is nonsingular. Therefore vanishing at the menu of 241 actual times implies identically zero for all those scalar jet functions.

Write \(\mathsf B_\delta^{\rm m}\) for the combined map using these samples instead of continuous traces. The preceding Vandermonde argument and energy equations give \eqref{eq:transversality} from \(\mathsf B_0^{\rm m}x=0,\ (\mathsf B_0^{\rm m})'x+\mathsf B_0^{\rm m}y=0\). The base kernel is again \(\N\), by interpolation and symmetry. The menu is fixed once the window is chosen and is independent of \(\delta\). There is no assumption of good numerical Vandermonde conditioning or of a minimal number of observations. Each time means separate expectations of the boundary Pauli basis (identity need not be measured).

\subsection{Uniform lower bound on moving feasible directions}
For each of the three actual record spaces use \(\mathsf B_\delta\) for the corresponding combined map. We have shown that the base kernel is \(\N\) and that the quotient first derivative of this map is injective on \(\N\).
Decompose any \(D=m+n\) with \(m\in\N^\perp,\ n\in\N\) orthogonally in the Hilbert--Schmidt norm. On the fixed 256-dimensional direct sum put
\[
J_\delta(m,n)=\mathsf B_\delta m+\delta^{-1}\mathsf B_\delta n,\qquad
J_0(m,n)=\mathsf B_0m+\mathsf B'_0n .
\]
Because \(\mathsf B_0n=0\), the analytic expansion gives \(J_\delta\to J_0\) in operator norm. If \(J_0(m,n)=0\), apply the jet quotient test with \(x=n,\ y=m\); it implies \(n=0\), then \(m=0\). The continuous norm of \(J_0\) on the compact Hilbert--Schmidt unit sphere has strictly positive minimum \(\gamma\) even for an infinite-dimensional target. For sufficiently small nonzero \(|\delta|\), \(J_\delta\) has minimum at least \(\gamma/2\). Thus for \(|\delta|\le1\),
\begin{equation}
\begin{split}
\|\mathsf B_\delta D\|
&=\|J_\delta(m,\delta n)\|\\
&\ge \frac{\gamma}{2}\sqrt{\|m\|_{\HS}^2+\delta^2\|n\|_{\HS}^2}\\
&\ge \frac{\gamma}{2}|\delta|\|D\|_{\HS}.
\end{split}
\label{eq:lower}
\end{equation}
This uniform estimate is valid for arbitrary moving differences in the full Hermitian space and both signs of \(\delta\). For \(D\in\E_\delta\), the energy component is exactly zero by projector interpolation under the actual \(H_\delta\). Therefore \eqref{eq:lower} bounds only the observed record on the feasible space; no energy error estimate or derivative observation is required. The constants depend on the fixed window and norm. In particular the bound is not asserted for imperfect population equality.

\section{Smoothly feasible physical upper bound}
\label{sec:upper}
A fixed old invisible vector need not remain feasible when the Hamiltonian changes. Use \(K\) from \eqref{eq:pair0} and \(D_0=K/\sqrt8\), which has HS norm one and belongs to \(\N\). Fix an orthonormal eigenbasis \(|j,0\rangle\) for \(H_0\). For small \(|\delta|\), choose
\begin{equation}
|j,\delta\rangle=
\frac{P_j(\delta)|j,0\rangle}{\|P_j(\delta)|j,0\rangle\|},
\qquad
U_\delta=\sum_j|j,\delta\rangle\langle j,0|.
\label{eq:transport}
\end{equation}
The denominators are positive near zero and real analytic (their squares are analytic and near one). The projectors are mutually orthogonal rank-one projections; thus \(U_\delta\) is real analytic, unitary, and \(U_0=\id\). This merely chooses compared initial states, not an additional operation in the experiment. Let
\[
K_\delta=U_\delta K U_\delta^\dagger,\qquad D_\delta=K_\delta/\sqrt8.
\]
Then \(\|D_\delta\|_{\HS}=1,\ \Tr D_\delta=0\), and for each actual energy,
\[
\Tr(D_\delta P_j(\delta))=\Tr(D_0P_j(0))=0 .
\]
The population equality is exact at every sufficiently small \(\delta\). Also \(D_\delta-D_0=O(|\delta|)\) in HS norm and \(F_0D_0=0\), so the uniform operator-norm expansion gives
\begin{equation}
\|F_\delta D_\delta\|
\le \|(F_\delta-F_0)D_0\|+\|F_\delta(D_\delta-D_0)\|
=O_I(|\delta|).
\label{eq:upper}
\end{equation}
This holds for the sup, \(L^2\), and finite-menu norms.

The concrete physical states are
\begin{equation}
\rho_\pm(\delta)=\frac{\id\pm K_\delta/2}{16}.
\label{eq:pair}
\end{equation}
Their spectra remain \((3/32)^4,(1/32)^4,(1/16)^8\), with multiplicities indicated, so both are strictly positive trace-one states and isospectral. Their populations under each actual \(P_j(\delta)\) are \(1/16\). Their difference is \(K_\delta/16\), HS norm \(\sqrt8/16\), and normalized difference \(D_\delta\). Unitary invariance gives \(\|K_\delta\|_1=8\), and hence
\[
\tfrac12\|\rho_+(\delta)-\rho_-(\delta)\|_1=\tfrac14.
\]
This matching upper bound is not an artifact of nonphysical directions or an approximate energy constraint. Together with \eqref{eq:lower}, \eqref{eq:upper} proves Theorem~\ref{thm:restore} and \(s_I(0)=0\).

\section{Minimal energy calibration and sharp two-channel conditioning}
\label{sec:calibrated-conditioning}

Theorems~\ref{thm:blind} and~\ref{thm:restore} distinguish states subject to the exact, actual energy-population constraint \eqref{eq:prior}. We now remove that constraint on the unknown density matrix, supplying instead a minimal number of predetermined scalar linear expectations with separately bounded errors. The dynamics remain exactly \eqref{eq:Hdelta} at \eqref{eq:witness}; no other coupling, pulse, or readout is introduced. In particular the fixed coefficient \(\varepsilon=1/10\) in \(H_0\) is not the error parameter \(\epsilon\) below.

Fix the same bounded nonempty interval \(I=(a,b)\) and the 241 times \eqref{eq:menu}. Denote the finite sampled version of \eqref{eq:record} by
\[
(\mathsf F_\delta D)_{\alpha,j}
=\Tr(D e^{it_j H_\delta}A_\alpha e^{-it_j H_\delta}),
\quad 0\le j\le240,
\qquad A_\alpha=\sigma_1^u\sigma_4^v,\quad u,v\in\{I,X,Y,Z\}.
\]
The identity record is retained for rank accounting; its value on a density matrix is known.
Write \(L_\delta=L+\delta V=10H_\delta\), \(L=10H_0\), \(V=10W\), \(W=Z_1Z_2-Z_3Z_4\), as before.
The proposed supplemental vector is
\begin{equation}
(\mathsf M_\delta D)_k=\Tr[D(H_\delta/30)^k],
\qquad k=1,\ldots,12 .
\label{eq:cc-moments}
\end{equation}
Every moment is of the \emph{actual} known Hamiltonian \(H_\delta\). The normalization is fixed: for \(|\delta|\le1\),
\[
\|H_\delta\|_{\op}\le 4+6+6+10+0.1+2|\delta|
\le28.1<30 ,
\]
using \(\|X_2X_3+Y_2Y_3\|_{\op}=2\). Thus each moment observable has operator norm at most one. The known \(k=0\) value is not counted.

Let \(\mathcal S=\{\rho\in\Herm(16):\rho\ge0,\Tr\rho=1\}\). The only data are reported real vectors \((y,z)\) satisfying
\begin{equation}
\|y-\mathsf F_\delta\rho\|_\infty\le\epsilon,\qquad
\|z-\mathsf M_\delta\rho\|_\infty\le\zeta,\qquad
\epsilon,\zeta\ge0 .
\label{eq:cc-data}
\end{equation}
There is no assumption of equal populations between possible states. All norms on data vectors here are coordinate sup norms. Define the deterministic minimax risk in half-trace distance by
\begin{equation}
R_\delta(\epsilon,\zeta)=
\inf_{T:\,(y,z)\mapsto\mathcal S}\
\sup_{\substack{\rho\in\mathcal S,\ (y,z)\\
\text{satisfying }\eqref{eq:cc-data}}}
\frac12\|T(y,z)-\rho\|_1.
\label{eq:cc-risk}
\end{equation}
The infimum permits rules depending on the known \(\delta\), the menu and the two error radii. One calibration is one predetermined scalar linear expectation, not one apparatus setting, outcome, copy, or spectral measurement.

\begin{theorem}[Minimal scalar calibration and anisotropic minimax stability]
\label{thm:calibrated-conditioning}
For the fixed witness \eqref{eq:witness}, the actual Hamiltonian \eqref{eq:Hdelta}, and the fixed menu \eqref{eq:menu}, there are \(0<\delta_*\le1\) and \(0<c\le C<\infty\), depending only on these choices and the normalization in \eqref{eq:cc-moments}, such that for every \(0<|\delta|\le\delta_*\):
\begin{enumerate}[label=(\roman*)]
\item The real rank of \(\mathsf F_\delta\) on \(\Herm(16)\) is 244, including trace. Its kernel is a 12-dimensional subspace of the \emph{actual} energy-diagonal space. On the traceless Hermitians the rank is 243 and the kernel is unchanged.
\item No fewer than 12 predetermined scalar linear expectations can supplement the boundary record to determine arbitrary density matrices exactly, even if their observables depend on the known \(\delta\) and need not commute with \(H_\delta\). The first 12 normalized powers in \eqref{eq:cc-moments} suffice.
\item For all \(\epsilon,\zeta\ge0\),
\begin{equation}
c\min\{1,\epsilon/|\delta|+\zeta\}
\le R_\delta(\epsilon,\zeta)
\le C\min\{1,\epsilon/|\delta|+\zeta\}.
\label{eq:cc-sharp}
\end{equation}
This is uniform in both signs of the imbalance and in all joint error paths. In particular \(R_\delta(0,0)=0\) for nonzero \(\delta\), and along nonzero \(\delta\to0\) the risk tends to zero if and only if
\(\epsilon=o(|\delta|)\) and \(\zeta=o(1)\).
\end{enumerate}
At balance \(\delta=0\) the formula with \(1/|\delta|\) is not defined, and the same data contract has \(R_0(\epsilon,\zeta)\ge1/8\), even when both errors vanish. No statement about the leading minimax constant or efficient numerical reconstruction is made.
\end{theorem}

\subsection{Actual spectrum, zero frequency, and the diagonal complement}
\label{subsec:cc-diagonal}

We recall the algebra underlying the certificate in Sec.~\ref{sec:witness} in order to make the additional calibration count explicit. The commuting involutions \(P=Z_1Z_2Z_3\), \(T=Z_4\), and \(Q=PT\) are conserved by \(H_\delta\). In the joint sector \((p,s)\) of \(P,T\), let \(u=z_1z_2\), \(v=z_2z_3\); then \(z_1=pv,\ z_2=pvu,\ z_3=pu,\ z_4=s\). In the \((u,v)\) coordinates the middle exchange flips \(u\) at \(v=-1\) with amplitude 6, whereas \(X_1X_2\) flips \(v\). This gives the actual block \eqref{eq:blocks}:
\[
H_{\delta;p,s}=[2(1+ps)+\delta(1-ps)]Z_u
 +(6+5p)Z_v+5s\id+\tfrac1{10}X_v+3X_u(\id-Z_v).
\]
In particular \(S=X_2X_3\) acts as \(X_u\), commutes with the balanced restriction on \(Q=-1\), and anticommutes with \(W\) there; \(W=0\) on \(Q=+1\). This is a restricted symmetry, not a global commutation assertion for \(S\).

The four integer characteristic polynomials of the blocks of \(L=10H_0\), in sector order \(++,+-,-+,--\), are
\begin{align*}
f_{++}&=x^4-200x^3-16002x^2+3392200x-38383999,\\
f_{+-}&=(x^2+40x-6001)(x^2+160x-13201),\\
f_{-+}&=(x^2-160x+5999)(x^2-40x-1201),\\
f_{--}&=x^4+200x^3+7998x^2-128200x-7999.
\end{align*}
The exact gap construction \eqref{eq:gap} multiplies the characteristic polynomials of \(L_{p,s}\otimes\id_4-\id_4\otimes L_{p',s'}\) for all ordered sector pairs. Independently evaluating it gives, modulo the prime \(1000003\),
\[
\begin{gathered}
\deg f=16,\quad \gcd(f,f')=1,\quad
G=x^{16}q_G,\quad \deg q_G=240,\\
q_G(0)=-134332,\quad \gcd(q_G,q_G')=1 ,
\quad f=\prod_{p,s} f_{p,s}.
\end{gathered}
\]
Here the constant is understood as a residue. Both \(f\) and \(q_G\) are monic integer polynomials, the factor \(x^{16}\) being present over the integers from the 16 equal-index gaps. The nonzero constant and square-free modular reductions certify 16 simple energies and 240 pairwise distinct nonzero ordered gaps over characteristic zero. Dividing all energies by 10 preserves the claims. Shrink \(\delta_*\), if necessary, so that these separations persist on \([-\delta_*,\delta_*]\). There are analytic labels \(E_i(\delta)\) and rank-one orthogonal spectral projectors \(P_i(\delta)\), \(1\le i\le16\).

For an arbitrary Hermitian \(D\), split
\[
D_d=\sum_iP_i(\delta)DP_i(\delta),\qquad D_o=D-D_d.
\]
These are orthogonal in Hilbert--Schmidt norm, and \(D_o\in\E_\delta\) exactly. The moment map annihilates \(D_o\). All simple eigenvectors have definite \(P,T\). A boundary Pauli containing \(X\) or \(Y\) on either end anticommutes with the corresponding involution, so its expectation in every energy eigenstate is zero. Thus the only possibly nonzero zero-frequency rows on the diagonal space are
\[
B_0=\id,\quad B_1=Z_1,\quad B_2=Z_4,\quad B_3=Z_1Z_4.
\]
Each diagonal \(D\) has a time-constant record, with at most four independent scalar entries. Independence is an arithmetic question, not a consequence of the selection rule alone.

For columns \(j=0,\ldots,15\), construct the integer trace-pairing matrix
\begin{equation}
\mathsf T_0=
\begin{pmatrix}
(\Tr B_rL^j)_{r=0:3,\ j=0:15}\\
(\Tr L^k L^j)_{k=1:12,\ j=0:15}
\end{pmatrix}.
\label{eq:cc-tracepair}
\end{equation}
Direct computation gives
\begin{equation}
\det\mathsf T_0=17585\pmod{65537},
\qquad
\det\mathsf T_0=762\pmod{1009}.
\label{eq:cc-det}
\end{equation}
The calculation is reproducible in computational-basis coordinates: for a basis vector with signs \(z_1,\ldots,z_4\), the diagonal of \(L\) is \(20(z_1z_2+z_3z_4)+60z_2z_3+50(z_1+z_4)\); the spin-\(1,2\) flip has amplitude 1 and the spin-\(2,3\) flip amplitude 60 when \(z_2\ne z_3\). Starting with the identity, compute powers through 15 by multiplication modulo either prime, take the indicated traces, and eliminate with row swaps and modular pivot inverses. For the top four rows the traces are diagonal sums with signs \(1,z_1,z_4,z_1z_4\). The bottom rows are the traces of products of the already computed powers. All these computations use integers. A nonzero determinant modulo a prime certifies a nonzero integer determinant over the reals.

Equivalently let \(\mathsf C_\delta\) be the actual 16-by-16 population matrix
\begin{equation}
\mathsf C_\delta=
\begin{pmatrix}
(\Tr B_r P_i(\delta))_{r=0:3,\ i=1:16}\\
((E_i(\delta)/30)^k)_{k=1:12,\ i=1:16}
\end{pmatrix}.
\label{eq:cc-pop}
\end{equation}
At balance \(\mathsf T_0=\operatorname{diag}(1,1,1,1,300^1,\ldots,300^{12})\mathsf C_0 \mathsf V_E\), where \((\mathsf V_E)_{ij}=(10E_i(0))^j\) is nonsingular by the simple spectrum. Hence \(\mathsf C_0\) is nonsingular and its top four rows are independent. Shrink \(\delta_*\) again to ensure that \(\mathsf C_\delta\) is nonsingular throughout the compact interval and that
\begin{equation}
K_C:=\sup_{|\delta|\le\delta_*}\|\mathsf C_\delta^{-1}\|_{\infty\to\infty}<\infty.
\label{eq:cc-KC}
\end{equation}
The four diagonal boundary rows have exactly rank four; their common kernel in the diagonal space is exactly 12-dimensional, including tracelessness. This proves the required minimal complement on the diagonal space: four DC rows with powers 1 through 12 determine all 16 populations, without powers 13 through 15.

For necessity, fix \(\delta\) in the specified neighborhood. Restrict any \(m<12\) predetermined real linear expectations, even expectations of noncommuting Hermitian observables, to this actual 12-dimensional energy-diagonal boundary kernel. They have a simultaneous nonzero Hermitian null vector \(D\); normalize \(\|D\|_{\op}=1\). Since \(B_0=\id\), \(\Tr D=0\). The two states
\[
\frac{\id}{16}\pm \frac{D}{32}
\]
are trace one and strictly positive (minimum eigenvalue at least \(1/32\)). Their entire boundary time records and their \(m\) additional scalar expectations coincide. Their half-trace distance is \(\|D\|_1/32\ge1/16\), because a traceless Hermitian with operator norm one has \(\|D\|_1\ge2\). The indistinguishability gives a noiseless minimax floor at least \(1/32\) for any such choice. Knowledge of trace cannot reduce the count because trace was already included among the four boundary rows. This establishes necessity even for choices of the additional observables that depend on the known imbalance.

\subsection{Exact balanced rank and first-order opening of coherence directions}
\label{subsec:cc-jet}

Recall \(\N\) of \eqref{eq:N}: the Hermitian space supported on \(\Pi_-=(\id-Q)/2\) and odd under \(S\). On \(Q=-1\), each of the two \(S\) eigenspaces has dimension four. The off-block Hermitian space has real dimension \(2\cdot4\cdot4=32\). At balance all compressed boundary orbits and energy powers are even under \(S\), by \eqref{eq:compress}; \(\N\) is in their joint kernel. At the simple-spectrum witness it is energy-off-diagonal. The balanced boundary rank is at most \(240-32+4=212\): at most 208 off-diagonal dimensions remain visible and at most four diagonal rows. The augmented rank is at most \(256-32=224\).

Use the rows \(B_k(\delta)=(i[L_\delta,\cdot])^k A_\alpha\), \(0\le k\le63\), for each of the 16 seeds. These exhaust the boundary Krylov spans, since each of the four grades for conjugation by \(P,T\) has dimension 64 and the generators preserve grades. Denote by \(A^{(12)}(\delta)\) the resulting 1024 rows together with \(L_\delta^k\), \(k=1,\ldots,12\), in that order. For comparison use the full matrix \(A(\delta)\) in Sec.~\ref{sec:jet}, including powers \(0,\ldots,15\). The energy rows in the reduced matrix differ from the normalized observed moments only by fixed factors \(300^k\). With \(A^{(12)}_0=A^{(12)}(0)\), \(A^{(12)}_1=(A^{(12)})'(0)\), the additional exact certificates are
\begin{center}
\begin{tabular}{lrrr}
\toprule
Row set & Rows & Base rank & First-jet block rank\\
\midrule
Boundary only &1024&212&--\\
Boundary and powers \(1,\ldots,12\)&1036&224&480\\
Boundary and powers \(0,\ldots,15\)&1040&224&480\\
\bottomrule
\end{tabular}
\end{center}
The first-jet block for a row matrix \(A_0,A_1\) is
\(\begin{pmatrix}A_0&0\\ A_1&A_0\end{pmatrix}\).
For the reduced set these are ungraded ranks at 65537 in binary-Pauli coordinates and independently at 1009 in computational-basis coordinates; the latter also rechecks the full set. The reduced indices in the full zero-based row listing are \(0,\ldots,1023\) and \(1025,\ldots,1036\), not the indices of powers 0 through 11.

For clarity, the computations use the recurrences \eqref{eq:jetboundary}--\eqref{eq:jetenergy}: \(B'_{k+1}=i[L,B'_k]+i[V,B_k]\), with zero seed derivative; for \(C_k=L^k\), \(C'_{k+1}=LC'_k+VC_k\), with \(C'_0=0\). Alternatively the Jordan recurrences of Sec.~\ref{sec:jet} give the energy rows and their derivatives. In the computational basis the real and imaginary parts of a Hermitian \(R+iT'\) obey \(i[L,R+iT']=-[L,T']+i[L,R]\); diagonal, upper real, and upper imaginary coordinates have invertible trace-pairing weights \(1,2,2\) in both halves of the block. All these are exact arithmetic tests, with the correction directions unrestricted. The reduced energy row set therefore differentiates the \emph{moving} constraint rather than freezing energy populations in the balanced basis.

The modular base ranks and block ranks are lower bounds on the real ranks. The analytic balanced upper bounds above establish equality for the base ranks, and \(\N\) is precisely the balanced augmented kernel for both choices of powers. To see why the block ranks are exact, let \(r=\rank A_0\), and let \(q\) be the rank of \(\ker A_0\ni x\mapsto[A_1x]\) in the quotient by \(\ran A_0\). From Lemma~\ref{lem:jet}, or projecting the block kernel onto the first coordinate, the rank is \(2r+q\le256+r=480\): the admissible first coordinates form a space of dimension \(256-r-q\), with each fiber of second coordinates of dimension \(256-r\). Hence \(q=32\) for either full or reduced row set and
\[
 A_0x=0,\quad A_1x+A_0y=0\quad\Longrightarrow\quad x=0,\quad y\in\N
\]
for all Hermitian \(x,y\). In particular the reduced certificate opens all hidden directions at first order. It is not just a rank test on a chosen pair, nor on derivatives restricted to a fixed subspace with no correcting perturbations.

We explain the transfer to the actual fixed menu and the conditioning on \(\E_\delta\), which are needed for the error law. Componentwise the spectrum gives
\begin{equation}
(\mathsf F_\delta D)_\alpha(t)
=b_{\alpha,0}+\sum_{i\ne j}e^{it(E_i(\delta)-E_j(\delta))}b_{\alpha,ij},
\quad
b_{\alpha,0}=\Tr(D_dA_\alpha),\quad
b_{\alpha,ij}=\Tr(DP_i(\delta)A_\alpha P_j(\delta)).
\label{eq:cc-fourier}
\end{equation}
In this formula the left side denotes the scalar trace prior to sampling. In particular all 16 same-index terms give a \emph{single} constant coefficient. Write \(\Omega_\delta=\{0\}\cup\{E_i(\delta)-E_j(\delta):i\ne j\}\). The menu is strictly interior since \(240/482<1/2\). For distinct frequencies and \(|\delta|\le\delta_*\), their difference satisfies
\[
0<h|\omega-\omega'|\le 4\|H_\delta\|_{\op}h\le1.124<2\pi .
\]
Consequently the \(241\times241\) matrix
\begin{equation}
\mathsf V_\delta=(e^{it_\ell\omega})_{\ell,\omega}
=((e^{ih\omega})^\ell)_{\ell,\omega}
\operatorname{diag}(e^{it_0\omega})
\label{eq:cc-vandermonde}
\end{equation}
is a nonconfluent Vandermonde matrix times a nonsingular diagonal matrix, including the zero-frequency node. Its inverse is continuous in the actual gap labels on the compact interval, so
\begin{equation}
 K_V:=\sup_{|\delta|\le\delta_*}\|\mathsf V_\delta^{-1}\|_{\infty\to\infty}<\infty .
 \label{eq:cc-KV}
\end{equation}
The norm is the absolute complex sup norm and induced row sum norm. The constant is for the fixed menu and need not be numerically small.

For the first jet at zero there is a stronger fact: \((\id-\Pi_-)+\Pi_-S\) conjugates \(H_\delta\) to \(H_{-\delta}\), so simplicity of the labeled energies implies \(E_i'(0)=0\) for every \(i\). Thus differentiating \eqref{eq:cc-fourier} at zero does not introduce \(t e^{it\omega}\) terms for any Hermitian input. Both base functions and first-jet combinations live in the span of the same 241 exponentials. Vanishing of their samples forces all coefficients zero by \eqref{eq:cc-vandermonde}; hence vanishing of all time Taylor coefficients gives the exact base and jet Krylov equations (the rescalings by 10 are fixed). The energy rows are directly included in the proof map. This is the fixed-menu transfer of Sec.~\ref{sec:time}, also valid for the reduced set. It neither assumes that gaps at nonzero \(\delta\) remain fixed nor measures high time derivatives.

For example use the full proof map \(\mathsf B_\delta=(\mathsf F_\delta,\mathsf C^{\mathrm{full}}_\delta)\), where \((\mathsf C^{\mathrm{full}}_\delta D)_k=\Tr(DL_\delta^k)\), \(k=0,\ldots,15\), with target norm equal to the sum of the boundary sup norm and the energy-vector Euclidean norm. This is only a proof map, not the proposed calibration contract. It is analytic in \(\delta\) and has the base kernel \(\N\) and the quotient first-jet injectivity just established. As in Sec.~\ref{sec:time}, decompose \(D=m+n\) with \(m\in\N^\perp,n\in\N\) orthogonally in HS norm. The rescaled map
\[
J_\delta(m,n)=\mathsf B_\delta m+\delta^{-1}\mathsf B_\delta n
\]
converges in operator norm to \(J_0(m,n)=\mathsf B_0m+\mathsf B'_0n\), which is injective by the quotient test. Compactness of the unit sphere gives minimum separation \(\gamma>0\) for \(J_0\). Shrink \(\delta_*\) to have minimum at least \(\gamma/2\) for \(J_\delta\). Thus, for \(0<|\delta|\le\delta_*\le1\),
\[
\|\mathsf B_\delta D\|
=\|J_\delta(m,\delta n)\|
\ge(\gamma/2)\sqrt{\|m\|_{\HS}^2+\delta^2\|n\|_{\HS}^2}
\ge c_I|\delta|\|D\|_{\HS},\qquad c_I=\gamma/2.
\]
On \(\E_\delta\), all proof energy rows vanish exactly, because they are functions of the actual Hamiltonian. Therefore
\begin{equation}
\|\mathsf F_\delta X\|_\infty\ge c_I|\delta|\|X\|_{\HS}
\qquad(X\in \E_\delta).
\label{eq:cc-coherence}
\end{equation}
This is precisely the required equal-population lower bound from Theorem~\ref{thm:restore} on a moving feasible subspace. Its matching upper order follows from the transported pair in Sec.~\ref{sec:upper} and below. The rank test does not by itself prove different noise amplification in different channels.

\subsection{Anisotropic inverse estimate and arbitrary-state recovery}
\label{subsec:cc-inverse}

Let \(a_D=\|\mathsf F_\delta D\|_\infty\), \(m_D=\|\mathsf M_\delta D\|_\infty\) for any Hermitian \(D\). Inverting \eqref{eq:cc-vandermonde} separately for each seed gives a bound \(K_V a_D\) on every scalar spectral coefficient in \eqref{eq:cc-fourier}. The constant term is exactly the signal of \(D_d\), and the 240 nonconstant terms reconstruct the samples of \(D_o\). In particular
\[
\max_\alpha|b_{\alpha,0}|\le K_V a_D,\qquad
\|\mathsf F_\delta D_o\|_\infty\le240K_V a_D .
\]
No population estimate obtained from noisy moment values is subtracted from the data: the Fourier separation uses only the known Hamiltonian and the boundary samples.

Let \(d_i=\Tr(DP_i(\delta))\). The top four coordinates of \(\mathsf C_\delta d\) are the four extracted DC values and the lower twelve are \(\mathsf M_\delta D\). By \eqref{eq:cc-KC},
\begin{equation}
\tfrac12\|D_d\|_1=\tfrac12\sum_i|d_i|
\le8K_C\max\{K_Va_D,m_D\}.
\label{eq:cc-diagonal-bound}
\end{equation}
This diagonal inverse is uniform \(O(1)\) in \(\delta\); it uses both the four DC rows and the twelve moments.
Using \(D_o\in\E_\delta\), the trace-norm inequality \(\|D_o\|_1\le4\|D_o\|_{\HS}\) in dimension 16, and \eqref{eq:cc-coherence}, one has
\begin{equation}
\tfrac12\|D_o\|_1\le 2\|D_o\|_{\HS}
\le (480K_V/c_I)a_D/|\delta|.
\label{eq:cc-offdiag-bound}
\end{equation}
If \(a_D=0\), this forces \(D_o=0\); the remaining diagonal kernel is exactly the 12-dimensional kernel of the four DC rows. Thus the boundary rank is \(256-12=244\) for nonzero \(\delta\), and on traceless Hermitians it is \(255-12=243\). Adding the twelve moments forces \(D_d=0\) as well, so the combined map is injective. Together with the necessity argument this proves parts (i) and (ii) of Theorem~\ref{thm:calibrated-conditioning}.

Combining \eqref{eq:cc-diagonal-bound} and \eqref{eq:cc-offdiag-bound}, with \(|\delta|\le1\), yields the uniform anisotropic inverse estimate
\begin{equation}
\tfrac12\|D\|_1\le C_1
\left(\frac{\|\mathsf F_\delta D\|_\infty}{|\delta|}
+\|\mathsf M_\delta D\|_\infty\right),
\qquad C_1=480K_V/c_I+8K_C(K_V+1).
\label{eq:cc-inverse}
\end{equation}
This estimate is for arbitrary Hermitian differences, not only equal-population directions. Indiscriminate use of the joint smallest-separation rate would instead bound the energy error by \(O(\zeta/|\delta|)\). The DC separation prevents that extraneous loss; no exact population prior is assumed.

\subsection{Sharp deterministic minimax bounds, including exact and capped regimes}
\label{subsec:cc-minimax}

\paragraph{Upper bound.}
For any consistent datum \((y,z)\), choose a density matrix \(\sigma\) satisfying both closed error boxes \eqref{eq:cc-data}; for definiteness, minimize the strictly convex squared HS norm over the nonempty compact convex feasible set. For inconsistent data return \(\id/16\). If \(\rho\) is any admissible true state, then \(D=\sigma-\rho\) satisfies \(a_D\le2\epsilon\), \(m_D\le2\zeta\). Equation~\eqref{eq:cc-inverse} gives loss at most \(2C_1(\epsilon/|\delta|+\zeta)\); the half-trace distance between any two density matrices is at most 1. Hence the upper bound in \eqref{eq:cc-sharp} holds with \(C=\max(1,2C_1)\), including either or both errors exactly zero. This is a deterministic existence argument, not a numerical algorithm with complexity or accuracy guarantees.

\paragraph{Common-report principle.}
If two density matrices have boundary and moment record differences of sup norms at most \(2\epsilon\) and \(2\zeta\) respectively, the midpoint of each record vector is a report admissible for both states. For that same pair of reports the estimator must make a worst half-trace error at least half the states' half-trace separation by the triangle inequality. This holds for a zero-width box as well. We construct two physical pairs, each with one channel identical.

\paragraph{Boundary-error adversary, exact energy calibration.}
Use \(K=\Pi_-Z_1Z_2=W/2\) of \eqref{eq:pair0}. It lies in \(\N\); \(K^2=\Pi_-\), its eigenvalues are \(+1\) four times, \(-1\) four times, and 0 eight times. Thus \(\|K\|_{\op}=1\), \(\|K\|_1=8\), \(\|K\|_{\HS}=\sqrt8\); its balanced populations and boundary samples vanish.
As in \eqref{eq:transport}, fix a normalized eigenbasis \(|i,0\rangle\) and choose
\[
 |i,\delta\rangle=\frac{P_i(\delta)|i,0\rangle}
 {\|P_i(\delta)|i,0\rangle\|},\qquad
 U_\delta=\sum_i|i,\delta\rangle\langle i,0|,\qquad K_\delta=U_\delta K U_\delta^\dagger .
\]
The denominators remain positive and analytic near zero, and \(U_\delta\) is analytic and unitary with \(U_0=\id\). Hence \(\Tr(K_\delta P_i(\delta))=\Tr(KP_i(0))=0\) exactly, and the spectrum and all norms of \(K_\delta\) are unchanged. This transport merely selects compared initial states, not a physical control. By analyticity and \(\mathsf F_0K=0\), \(\|\mathsf F_\delta K_\delta\|_\infty=O_I(|\delta|)\). Along with \eqref{eq:cc-coherence}, this gives matching order for the worst equal-population normalized separation.

Choose a fixed finite \(A\ge1\) such that
\(\|\mathsf F_\delta(K_\delta/16)\|_\infty\le A|\delta|\) throughout the small two-sided interval. For nonzero \(\delta\), let
\[
t=\min\{1,2\epsilon/(A|\delta|)\},\qquad
\rho_\pm=\frac{\id\pm tK_\delta/2}{16}.
\]
Both states have trace one and minimum eigenvalue at least \(1/32\), including \(t=1\). Their actual energy populations are all \(1/16\) and they have identical moments of every order. Their record difference is at most \(tA|\delta|\le2\epsilon\) in the boundary channel and zero in the moment channel, whereas their half-trace separation is \(t/4\). The common reports give
\[
R_\delta(\epsilon,\zeta)\ge t/8
\ge c_b\min\{1,\epsilon/|\delta|\},
\qquad c_b=\tfrac18\min\{1,2/A\}.
\]

\paragraph{Moment-error adversary, exact boundary data.}
At each nonzero \(\delta\) choose an actual energy-diagonal boundary-blind Hermitian \(D_\delta\) with \(\|D_\delta\|_{\op}=1\) from the 12-dimensional kernel; it is traceless. No smooth choice in \(\delta\) is required for a pointwise minimax lower bound. With \(2\le\|D_\delta\|_1\le16\), put
\[
s=\min\{1,2\zeta\},\qquad
\tau_\pm=\id/16\pm sD_\delta/32 .
\]
Again these have trace one and minimum eigenvalue at least \(1/32\) even at \(s=1\). Their boundary records agree exactly at all times. Their difference \(sD_\delta/16\) has moment-vector sup norm at most \(s\|D_\delta\|_1/16\le s\le2\zeta\) by the normalization \(\|(H_\delta/30)^k\|_{\op}\le1\). Their half-trace separation is \(s\|D_\delta\|_1/32\ge s/16\), so
\[
 R_\delta(\epsilon,\zeta)\ge s/32\ge \tfrac1{32}\min\{1,\zeta\}.
\]
The states need not be isospectral in this second construction; the unknown state is arbitrary.

\paragraph{Combination and the balanced point.}
The two separate pairs are sufficient: no common adversary saturating both channels at once is required. For all \(x,y\ge0\),
\[
\max\{\min(1,x),\min(1,y)\}\ge\tfrac12\min(1,x+y).
\]
Apply this with \(x=\epsilon/|\delta|\), \(y=\zeta\) and \(c=\tfrac12\min\{c_b,1/32\}\). This establishes the lower bound in \eqref{eq:cc-sharp}, including both signs, the zero-error axes, the jointly exact datum, and the saturated regimes. In particular the two-sided rate proves the claimed necessary and sufficient precision along nonzero \(\delta\to0\): the boundary error must be \(o(|\delta|)\), but the energy error need only be \(o(1)\).

At \(\delta=0\) do not assign a value to \(0/0\) in the rate. The pair \eqref{eq:pair0} has equal balanced boundary samples and all energy moments, with half-trace distance \(1/4\); the same exact reports are therefore jointly admissible at every \(\epsilon,\zeta\ge0\). It follows \(1/8\le R_0(\epsilon,\zeta)\le1\). This is the original obstruction, not a new restoration mechanism. The proof of Theorem~\ref{thm:calibrated-conditioning} is complete.

The reduced rank and exact trace-pairing certificates establish the minimal calibration for this particular prescribed end-spin algebra and rational witness. The two-channel theorem concerns known static \(\delta\), fixed times, and deterministic scalar expectation errors. It does not count experimental settings, establish a uniform result over windows or Hamiltonians, or imply an adaptive, statistical, finite-shot, or apparatus-level guarantee.

\section{Exact reproducibility}
\label{sec:repro}
The rank certificates are finite arithmetic checks, accompanied by the analytic upper bounds in the proof. We describe both coordinate realizations to make the calculation reproducible without a numerical eigenbasis.

\paragraph{Computational-basis Hermitian coordinates.}
For \(B=R+iT'\) with \(R\) real symmetric and \(T'\) real antisymmetric, record 16 diagonal entries, 120 upper-triangular real entries, and 120 upper-triangular imaginary entries. The trace pairing uses weights 1 or 2; omitting the common invertible diagonal column metric in both jet components preserves block rank. With \(z_j=\pm1\) on a computational vector the diagonal of \(L\) is \(20(z_1z_2+z_3z_4)+60z_2z_3+50(z_1+z_4)\); flip sites 1,2 with amplitude 1, and 2,3 with amplitude 60 when \(z_2\ne z_3\). \(V\) is diagonal \(10(z_1z_2-z_3z_4)\). For either \(L\) or \(V\),
\[
i[L,R+iT']=-[L,T']+i[L,R].
\]
In the original first-jet checker the recurrences \eqref{eq:jetboundary}--\eqref{eq:jetenergy} generate real integer rows with reduction at each step. Grade membership of a coordinate depends only on whether its two indices agree or disagree in \(P,T\) eigenvalues. Each grade has 64 columns. For each prime one forms the local \(A_0,A_1\) and \(\mathcal B\), then performs exact Gaussian elimination, using modular inverses of nonzero pivots.

\paragraph{Independent binary-Pauli coordinate check.}
The Pauli words are an orthogonal real basis with \(\Tr(P_iP_j)=16\delta_{ij}\). One independent implementation labels a word by four-bit masks \((x,z)\), \(P(x,z)=i^{\mathrm{popcount}(x\mathbin{\&}z)}X^xZ^z\), with the first site the high bit. Multiplying two such words produces \((x\oplus u,z\oplus v)\) with phase exponent, modulo four,
\begin{align*}
e={}&\mathrm{popcount}(x\mathbin{\&}z)+
     \mathrm{popcount}(u\mathbin{\&}v)\\
   &-\mathrm{popcount}((x\oplus u)\mathbin{\&}(z\oplus v))+
     2\mathrm{popcount}(z\mathbin{\&}u).
\end{align*}
Anticommuting terms have odd \(e\), yielding real \(i[\cdot,\cdot]\) coefficients \(-2,+2\) for \(e=1,3\), and commuting terms have even \(e\), yielding Jordan multiplication coefficients \(+1,-1\) for \(e=0,2\). Build the two real commutator and two Jordan generators directly from the Pauli coefficients of \(L,V\), start each jet with zero derivative, and apply \eqref{eq:jetboundary} and the Jordan form of \eqref{eq:jetenergy}. This is independent of the computational-entry implementation. It computes both the four grade ranks and the full ungraded \(2080\times512\) block rank at 65537, including all Hermitian correction coordinates. It also forms \eqref{eq:gap} by Kronecker Hamiltonians and verifies the exact rational polynomial gcd.

\paragraph{Reproduction files.}
The accompanying archive contains the four original research-stage checkers extracted byte-for-byte from their authenticated records. The balanced Pauli checker, \texttt{check\_t144.py}, verifies Table~\ref{tab:base}, the exact physical alias, and the sector and ordered-gap polynomials. \texttt{check\_t144\_r02.py} independently checks the balance ranks and the resultant. \texttt{check\_t144\_r03.py} verifies the first-jet block at three primes and the resultant. \texttt{check\_t144\_r04.py} verifies the first-jet results in the separate binary-Pauli implementation at a new prime, the ungraded full rank, and the exact gap polynomial and physical base spectra. All checks are deterministic, exact, and require no random eigenvector samples, floating-point rank tolerances or Internet access. The relevant matrix products and rank elimination residues remain in the signed integer range in both NumPy implementations. Exact outputs, predecessor-record SHA-256 identities, and build/run instructions are included; the complete proof is in this manuscript. The nonzero modular minors establish the lower ranks; symmetry and Lemma~\ref{lem:jet} establish the corresponding real upper ranks.

\subsection*{Minimal-calibration certificates}
For Theorem~\ref{thm:calibrated-conditioning}, the accompanying \texttt{check\_t144\_b\_preflight.py} is the original authenticated reduced-map checker. In binary-Pauli coordinates modulo 65537 it verifies the boundary base rank 212 and the 1036-row reduced base and first-jet block ranks 224 and 480, selecting powers \(1,\ldots,12\) in addition to the 1024 boundary rows. The independently implemented \texttt{check\_t144\_b\_r02.py} constructs \(L,V\) directly in computational-basis coordinates, checks the four sector characteristic polynomials and the ordered gap quotient modulo 1000003, and independently obtains the base/jet ranks 224/480 for both the reduced and full row sets modulo 1009. For the trace-pairing determinant \eqref{eq:cc-tracepair}, the latter gives the exact residues 17585 modulo 65537 and 762 modulo 1009, verifying \eqref{eq:cc-det}. Nonzero modular minors are lower certificates; the symmetry bounds and Lemma~\ref{lem:jet} supply the corresponding real upper bounds. Both checkers are deterministic and exact, require NumPy and SymPy, and use no numerical eigensolver or floating-point rank threshold. They accompany the original four checkers, rather than replacing them.

\section{Relation to earlier work and scope}
Dynamical observability and finite generator Krylov tests are standard antecedents. Peruzzo, Grigoletto and Ticozzi \cite{Peruzzo} give continuous-time generator and rank criteria (Proposition 3 and Section IV.2), discuss analytic parametric observability (Section IV.6), and analyze a four-spin system with joint access to the \emph{middle} two spins and a different Hamiltonian (Section VII, Eq.\ (25)). Their all-one unitary example has a 10-dimensional nonobservable space, and they report no observable case in a random parameter survey; a dissipative modification restores observability in their example. These results establish important methodological precedent, including the use of measurement times. Generic maximal rank is qualitatively different from a sharp smallest-separation law at a specified rank-deficient point, and their measurement and energy-prior contracts differ from ours.

Merkel et al.\ \cite{Merkel} analyze single-observable stroboscopic orbits and missing diagonal information. In their parity-symmetric kicked-top example the two parity spaces of dimensions three and four lose opposite-parity off-block coherences; alternating kicks improve typical reconstructions. This establishes the underlying symmetry principle and the usefulness of removing obstructing symmetry. Our claim is not novelty of that principle: it concerns the restricted minus-sector cancellation under balanced static end couplings, its exact rank with a stipulated energy prior, and a certified first-order transverse opening of every one of the 32 hidden directions by one prescribed static imbalance. The result entails a matched worst-direction rate for actual fixed-aperture traces, rather than an average-fidelity claim. The dynamical tomography framework of Kech \cite{Kech} and controlled observability analysis of D'Alessandro \cite{DAlessandro} also illustrate the importance of the measurement and dynamics assumptions. Boundary-access Hamiltonian identification \cite{BurgarthMaruyama,BurgarthChain,BurgarthQuadratic} targets unknown couplings or quadratic generators, rather than this passive arbitrary-state question with known fixed dynamics.

The generalized state-reconstruction and observability frameworks in \cite{Peruzzo,Kech,Merkel} already account for incomplete operator orbits, rank criteria, and constrained-state recovery. The additional result here is not a general minimal-observable theorem or a new generic observability criterion. It is the exact dimension of the diagonal deficiency of this prescribed end-spin algebra, the certified complementary first twelve powers of its actual Hamiltonian, and the sharp separation of deterministic boundary and moment errors in the arbitrary-state minimax risk. In particular a single combined-map small singular value would not by itself distinguish the two error scales.

The conclusions are deliberately limited. For the balanced family the negative statement with the energy-population prior is universal, with generic exact kernel as specified in Theorem~\ref{thm:blind}. The positive stability theorem with the exact prior, Theorem~\ref{thm:restore}, is proved only locally at \eqref{eq:witness} along \eqref{eq:Hdelta}. Theorem~\ref{thm:calibrated-conditioning} removes the exact prior only at this same known static witness with the specified fixed 241-time menu, by supplying the minimal complementary scalar expectations with separate deterministic error bounds. Boundary observations alone still have a 12-dimensional kernel at small nonzero imbalance. Moreover the balanced point is not covered by the punctured-neighborhood error formula. The inverse constants may be large and depend on the fixed interval and moment normalization. No theorem here concerns unknown Hamiltonians, arbitrary couplings, changing windows, optimized time menus or constants, adaptive calibration, apparatus settings, statistical or finite-shot errors, copy complexity, calibration of the dynamics, or device performance. The energy moments are stipulated scalar expectation data with known error radii, not asserted to be freely or efficiently accessible. The proof uses no extra controls or additional boundary observables. The literature comparison is targeted, not an exhaustive priority claim.

In sum, the balanced obstruction and exact first-jet certificate establish sharp static-asymmetry restoration on equal-population differences. The diagonal trace-pairing certificate and uniform actual-frequency decomposition then establish arbitrary-state reconstruction using exactly twelve additional scalar linear expectations in the local nonzero-imbalance regime. The deterministic minimax loss is sharp in order, with the boundary precision required at scale \(o(|\delta|)\) but the energy-moment precision only required to be \(o(1)\) for convergence along nonzero imbalance tending to balance. The two physical adversarial pairs and the balanced exact alias delimit the scope of this model-specific result.

\section*{AI usage declaration}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\section*{Data and code availability}
No external dataset is needed. The exact arithmetic verification code and recorded outputs are included in the supplementary archive.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}